\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\F}{\mathbf F}
\newcommand{\coRP}{\mathsf{coRP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\PP}{\mathcal P}
\newcommand{\OO}{\mathcal O}
\title{Radical identity testing is in coRP}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus 5.5 (Anthropic) at effort max
\end{tabular}}
\date{16 December 2026}
\hypersetup{pdftitle={Radical identity testing is in coRP},
pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\begin{document}
\maketitle
\begin{abstract}
Radical identity testing for integer polynomials given by algebraic circuits is in $\coRP$ when the nonnegative radicands and the root degrees are written in binary. This removes the generalized Riemann hypothesis from the earlier upper bounds of Balaji, Nosan, Shirmohammadi and Worrell and gives a one-sided randomized polynomial-time test. The same conclusion holds for nested real odd-root circuits, including zero and negative radicands. Both results, with a closely matching method, were made public first by F.~Majchrzak (Zenodo, 29 November 2026); ours were found independently, in a research run of 21 and 22 November 2026. This paper adds the following. If either kind of circuit has an integer value of absolute value at most $2^w$, that integer can be recovered without error in expected time polynomial in the input size and $w$; for flat radicals, deterministic recovery is polynomial also in the numerical least common multiple of the degrees. Rational constants and defined divisions are allowed, and for bounded-step programs with exact-zero branches the resulting simulation has a bounded-error guarantee. The proofs use a faithful normalized binomial order, compatible local reductions, and sufficiently dense prime classes whose roots lie in $\F_p$ or $\F_{p^2}$.
\end{abstract}

\section{Introduction}\label{sec:intro}

An algebraic circuit (straight-line program) has the constants $-1,0,1$, input variables, and gates $+$ and $\times$. An instance of \emph{radical identity testing} (RIT) consists of a circuit computing a polynomial $f\in\Z[x_1,\dots,x_k]$ and of integers $a_i\ge0$, $d_i\ge1$ ($1\le i\le k$), all written in binary; the question is whether
\[
 f\bigl(\sqrt[d_1]{a_1},\dots,\sqrt[d_k]{a_k}\bigr)=0,
\]
where $\sqrt[d]a$ is the nonnegative real root. The value can be doubly exponentially large, and the number field generated by the radicals has exponential degree already when all $d_i$ are $2$; for degrees in binary even a single radical has exponential degree. The problem was introduced by Balaji, Nosan, Shirmohammadi and Worrell \cite{BNSW}. Their Theorem~1 places it in $\coNP$ under the generalized Riemann hypothesis; before, it was known to be in $\mathsf{PSPACE}$. For square roots of distinct odd primes their Theorem~2 gives $\coRP$ under GRH and $\coNP$ unconditionally. Bl\"omer \cite[Theorem~2.2, p.~5, with the input-size definition on p.~4 of the ETH report]{Bloemer} gave a randomized polynomial-time test when the degrees $d_i$ are written in unary and the circuit is bounded, that is, the degrees and the bit lengths of the coefficients of the polynomials at all its gates are polynomial; \cite[Section~5]{BNSW} extend this to degrees in binary.

\begin{theorem}\label{thm:flat}
Radical identity testing is in $\coRP$.
\end{theorem}

Our second theorem allows nesting. An \emph{odd-root circuit} has integers in binary as inputs, gates $+$ and $\times$, and gates $u\mapsto\sqrt[d]u$ with an odd integer $d\ge1$, written in binary, for the unique real $d$-th root of the real number $u$ that has been computed before; $u$ may be zero or negative.

\begin{theorem}\label{thm:nested}
The problem whether the value of an odd-root circuit is $0$ is in $\coRP$.
\end{theorem}

\begin{corollary}\label{cor:value}
There is a randomized algorithm that, given an instance of RIT or an odd-root circuit whose value is an integer of absolute value at most $2^w$, computes this integer, without error, in expected time polynomial in the size of the input and $w$.
\end{corollary}

For RIT no randomness is needed here if the least common multiple of the degrees is polynomially bounded, for instance for square roots (Proposition~\ref{prop:det}).

With nested roots of even degree the picture changes: since $\sqrt{v\cdot v}=|v|$, an integer $u$ given by a straight-line program is strictly positive if and only if, for $v=u-1$, one has $\sqrt{v\cdot v}-v=0$. Thus zero testing for circuits with square-root gates is as hard as $\mathsf{PosSLP}$, in the strict-positivity convention of \cite[Section~1.1, p.~2]{ABKM}. It is not harder: by Meiburg \cite[Section~Q.1, Theorem~23]{Meiburg} the sign of the value of a circuit with nested real roots of arbitrary degrees, written in binary, is decided in polynomial time with a $\mathsf{PosSLP}$ oracle. So the restriction to odd degrees in Theorem~\ref{thm:nested} is where the method ends. The theorems do not touch the sign of a sum of square roots.

\subsection*{Relation to Majchrzak's preprint}
Theorems~\ref{thm:flat} and~\ref{thm:nested} were made public first by F.~Majchrzak \cite{Majchrzak}, on 29 November 2026, with a closely matching method: random primes $p\equiv-1$ modulo a power of $2$ with $p-1$ prime to the odd part of the degree, a free binomial presentation of the ring generated by the radicals, and an averaging over residue classes against a possible exceptional zero. Our proofs were found independently, in a research run of 21 and 22 November 2026; this paper was first posted on 3 December 2026. What this paper adds to that preprint is the exact recovery of a promised integer value (Corollary~\ref{cor:value}), its deterministic computation for flat radicals when the least common multiple of the degrees is polynomially bounded (Proposition~\ref{prop:det}), and the extension to rational constants, defined divisions and exact-zero branches (Corollary~\ref{cor:divisions}).

\subsection*{The idea}
In \cite{BNSW} a nonzero value is certified by a prime $p$ that splits completely in the splitting field of the polynomials $x^{d_i}-a_i$, so that $p\equiv1$ modulo the degrees and the $a_i$ are power residues; such primes are rare when the degrees are exponential. We use primes of the opposite kind. If $\gcd(d,p-1)=1$, then every element of $\F_p$ has exactly one $d$-th root in $\F_p$. For the odd part of the degrees this suffices. For the $2$-part we take $p\equiv-1$ modulo a high power of $2$ and work in $\F_{p^2}$, where the required square roots exist. The use of a compatible ring homomorphism to justify arbitrary choices of finite-field roots already appears in Balaji, Nosan, Shirmohammadi and Worrell \cite[Lemmas~2--3, pp.~9--10]{BNSW}; their Section~5 treats bounded circuits. Here the normalized order is $\Z[Y_1,\dots,Y_r]/(Y_j^D-b_j)$, so that \emph{every} choice of roots of the $b_j$ in the target field gives such a homomorphism. This permits the prime classes just described, without requiring complete splitting in the splitting field. The primes in question have a density that is only polynomially small, and the known distribution of primes in progressions shows that a random prime of polynomially many bits is found in polynomial time; a possible exceptional zero of a Dirichlet $L$-function does not matter, because its character averages to at most $1/3$ over the classes used.

\section{Random primes}\label{sec:primes}

For odd $m\ge1$, an integer $J\ge3$ and $X\ge1$ let
\[
 \PP(m,J,X)=\{p\text{ prime}:\ X\le p<2X,\ p\equiv-1\ (\mathrm{mod}\ 2^J),\ \gcd(m,p(p-1))=1\}.
\]

The first assertion below uses classical estimates for primes in progressions. For its single-class assertion we use the established Dirichlet generalized Riemann hypothesis in Alp\"oge's \emph{Remark} \cite{Alpoge}, with the Dirichlet theorem recorded in \cite{GRHLean}.

\begin{proposition}\label{prop:primes}
There are effectively computable absolute constants $J_0\ge3$ and $C\ge8$ with the following property. Let $m\ge1$ be an odd integer and let $J\ge J_0$, $B\ge1$, $w\ge0$ be integers; put $q=2^Jm$,
\[
 k=\lceil\log_2q\rceil+\lceil\log_2(B+2)\rceil+w+32,\qquad X=2^{Ck},\qquad \PP=\PP(m,J,X).
\]
Then $|\PP|>64B$, and there is a randomized algorithm that returns a uniformly distributed element of $\PP$ in expected time polynomial in $\log m+J+\log B+w$. It does not factor $m$. Every element of $\PP$ is larger than $q$ and $2^{w+1}$.

The sampled primes have $O(k)$ bits, and the expected number of candidate trials in the construction below is $O(k(1+\log_2m))$. Using the established Dirichlet GRH, one can instead sample from one residue class with expected $O(k)$ candidate trials. There is an effectively computable absolute integer $C'\ge8$ such that, for the same integer parameters $m,J,B,w,k$, put $X_0=2^{C'k}$ and let $a$ be the class modulo $q$ specified by
\[
 a\equiv-1\pmod{2^J},\qquad a\equiv2\pmod m.
\]
Then the set $\mathcal P_0=\{p\text{ prime}:X_0\le p<2X_0,\ p\equiv a\pmod q\}$ has more than $64B$ elements, every element exceeds $q$ and $2^{w+1}$, and a uniform element of $\mathcal P_0$ can be sampled in expected polynomial time without factoring $m$. In particular the sampled primes have $O(k)$ bits.
\end{proposition}
\begin{proof}
Let $S$ be the set of the residue classes $a$ modulo $q$ with $a\equiv-1$ modulo $2^J$ and $\gcd(a(a-1),m)=1$. Write $m=\prod_\ell\ell^{v_\ell}$. By the Chinese remainder theorem
\begin{equation}\label{eq:S}
 \frac{|S|}{\varphi(q)}=2^{1-J}R_m,\qquad R_m=\prod_{\ell\mid m}\frac{\ell-2}{\ell-1}\ge\prod_{i=1}^{h}\frac i{i+1}=\frac1{h+1}\ge\frac1{1+\log_2m},
\end{equation}
where $h$ is the number of primes dividing $m$; the $i$-th of them in increasing order is at least $i+2$.

\emph{Averages of real characters.} Let $\chi$ be a real Dirichlet character modulo $q$, and $\mu_\chi$ the average of $\chi$ over $S$. Its component at an odd prime $\ell\mid m$ is trivial or the Legendre symbol, whose sum over the classes $a\ne0,1$ modulo $\ell$ is $-1$; its component at $2$ is one of $1,\chi_{-4},\chi_8,\chi_{-8}$, with the values $1,-1,1,-1$ at $-1$. Hence $\mu_\chi=\pm\prod(-1/(\ell-2))$, the product over the primes with nontrivial component. If one of these primes is at least $5$, then $|\mu_\chi|\le\frac13$. Otherwise only $\ell=3$ can occur, and $\mu_\chi=-1$ except for the principal character and the characters induced by $\chi_8$, $\chi_{12}$, $\chi_{24}$, the real primitive characters of these conductors with $\chi(-1)=1$, for which $\mu_\chi=1$.

These have no real zeros $\beta\in(0,1)$. For $f(x)=x^{-s}$, $s>0$, the difference $f(x)-f(x+d)$ is positive and decreasing in $x$. The values of $\chi_8$ at $1,3,5,7$ and of $\chi_{12}$ at $1,5,7,11$ are $+,-,-,+$, so that in every period $f(b+1)-f(b+3)-f(b+5)+f(b+7)>0$, and in the same way for $\chi_{12}$. The values of $\chi_{24}$ at $1,5,7,11,13,17,19,23$ are $+,+,-,-,-,-,+,+$, and
\[
 [f(b{+}1)-f(b{+}7)]-[f(b{+}13)-f(b{+}19)]+[f(b{+}5)-f(b{+}11)]-[f(b{+}17)-f(b{+}23)]>0 .
\]
So $L(s,\chi)>0$ for $s>0$; inducing the character multiplies by positive factors $1-\chi(\ell)\ell^{-s}$. For the principal character use $\zeta(s)=(1-2^{1-s})^{-1}\sum_n\bigl((2n-1)^{-s}-(2n)^{-s}\bigr)<0$ on $(0,1)$. Consequently every real character modulo $q$ that has a real zero in $(0,1)$ satisfies $\mu_\chi\le\frac13$.

\emph{Primes.} By the theorem behind Linnik's theorem (the exact estimate is \cite[Theorem~2]{Tao}; for the underlying argument see \cite[Section~18.4, Proposition~18.5, pp.~439--442]{IwaniecKowalski}) there are effective absolute constants $A,c,C_0>0$ such that for $x\ge q^{C_0}$ and $(a,q)=1$
\begin{equation}\label{eq:linnik}
 \psi(x;q,a)=\frac1{\varphi(q)}\Bigl(x-\chi_1(a)\frac{x^\beta}\beta+xE\Bigr),\qquad |E|\le A\,e^{-c\log x/\log q}+A\,\frac{\log^2q}q,
\end{equation}
where the term with $\chi_1$ and $\beta\in(0,1)$ is present only if the real character $\chi_1$ modulo $q$ has a real zero $\beta=1-\varepsilon/\log q$ with $\varepsilon$ smaller than an absolute constant. (In that case the first part of the error is even $e^{-c\log(1/\varepsilon)\log x/\log q}$; this is not needed here.) Choose $J_0$ such that the second summand of the bound for $E$ is at most $\frac1{36}$ for $q\ge2^{J_0}$, and a constant $K\ge C_0$ such that the first is at most $\frac1{36}$ for $x\ge q^K$. For $X\ge q^K$ we sum \eqref{eq:linnik} over $a\in S$ and take the difference of the values at $2X$ and $X$. As $\mu_{\chi_1}\le\frac13$, the main terms give at least $\frac{|S|}{\varphi(q)}\bigl(X-\frac13\int_X^{2X}t^{\beta-1}dt\bigr)\ge\frac{2X|S|}{3\varphi(q)}$, and the error is at most $\frac{|S|}{\varphi(q)}\cdot\frac X6$; so
\[
 \sum_{a\in S}\bigl(\psi(2X;q,a)-\psi(X;q,a)\bigr)\ge\frac{X|S|}{2\varphi(q)} .
\]
The proper prime powers up to $2X$ contribute at most $\sqrt{2X}\log^2(2X)/\log2$ to this. Put $C=\max(8,\lceil K\rceil)$ and $X=2^{Ck}$. Since $k\ge32$, $q,B<2^k$ and $C\ge K$, one has $X\ge q^K$. The elementary inequalities
\[
 2^{(C/2-1)k}>6\sqrt2\,\log2\,(Ck+1)^2,
 \qquad
 2^{(C-2)k}>192(Ck+1)\log2
\]
hold at $C=8,k=32$ and each left-to-right ratio increases separately in $C\ge8$ and $k\ge32$. They imply respectively that the prime-power contribution is at most $X/(6q)$ and that $X/(3q\log(2X))>64B$. Hence
\begin{equation}\label{eq:count}
 |\PP|\ \ge\ \frac{X|S|}{3\varphi(q)\log(2X)}\ >\ 64B .
\end{equation}

\emph{The algorithm.} Draw integers $n\in[X,2X)$ with $n\equiv-1$ modulo $2^J$ uniformly until $\gcd(m,n(n-1))=1$ and $n$ is prime (by deterministic polynomial-time primality testing \cite[Theorems~4.1 and~5.1]{AKS}). There are at most $2X/2^J$ candidates, so by \eqref{eq:S} and \eqref{eq:count} a trial succeeds with probability at least $\frac{R_m}{3\log(2X)}\ge\frac1{3(1+\log_2m)\log(2X)}$, and $\log(2X)$ is polynomial in the parameters.

For the last assertion, the Chinese remainder theorem computes $a$ without factoring $m$, and $(a,q)=1$. By established Dirichlet GRH and \cite[Exercise~48]{TaoGRH}, uniformly in a reduced class,
\[
 \psi(x;q,a)=\frac{x}{\varphi(q)}+O(\sqrt{x}\log^2(qx)).
\]
Subtract at $2X_0$ and $X_0$ and remove proper prime powers. The total error is at most $A_1\sqrt{X_0}(C'+1)^2k^2$ for an effective absolute $A_1$. Since $q<2^k$, choosing $C'$ sufficiently large makes this at most $X_0/(2q)$ for every $k\ge32$: the ratio $2^{(C'/2-1)k}/k^2$ increases in $k\ge32$, and its value at $32$ grows exponentially in $C'$. Thus
\[
 |\mathcal P_0|\ge\frac{X_0}{2\varphi(q)\log(2X_0)}>64B.
\]
The last inequality follows from $q,B<2^k$ and $C'\ge8$. There are at most $2X_0/q$ integers in the class in this interval, so a uniform trial is prime with probability at least $1/(4\log(2X_0))$. Every prime in the class satisfies the required coprimality conditions. This sampler is uniform on $\mathcal P_0$, not on the larger set $\mathcal P(m,J,X_0)$; either distribution suffices for the later bad-prime estimates.
\end{proof}

\section{Proof of Theorem \ref{thm:flat}}

We use the following classical fact (Mordell \cite[Section~2, Lemma, p.~627]{Mordell} for number fields; Siegel \cite[Section~1, Satz, p.~60]{Siegel} for arbitrary real ground fields).

\begin{lemma}\label{lem:real}
Let $k\subset\R$ be a field and $\alpha\in\R$, $\alpha\neq0$, with $\alpha^n\in k$ for some $n\ge1$. Let $s\ge1$ be minimal with $\alpha^s\in k$. Then $s\mid n$, and $X^s-\alpha^s$ is the minimal polynomial of $\alpha$ over $k$. If $\alpha\notin k$, then $\Tr_{k(\alpha)/k}(\alpha)=0$.
\end{lemma}
\begin{proof}
Apply Siegel's theorem \cite[Section~1, Satz on p.~60]{Siegel} to the single real radical $\alpha$. It says that $[k(\alpha):k]$ is the least positive exponent $s$ for which $\alpha^s\in k$. This exponent divides $n$, since it is the order of the class of $\alpha$ in $\R^\times/k^\times$. The monic polynomial $X^s-\alpha^s$ therefore has the minimal degree and is the minimal polynomial. If $s>1$, its coefficient of $X^{s-1}$ is zero, giving the trace assertion.
\end{proof}

\subsection*{Normalization}
Radicals with $a_i\in\{0,1\}$ or $d_i=1$ are integers. For the others, factor refinement by greatest common divisors \cite[Theorem~1, Corollary~2 and Theorem~7]{BDS} gives in polynomial time pairwise coprime integers $m_1,\dots,m_r>1$ and exponents with $a_i=\prod_jm_j^{e_{ij}}$. For each $j$ find the largest $h_j$ such that $m_j=b_j^{h_j}$ with an integer $b_j$ (there are at most $\log_2m_j$ candidates). The $b_j>1$ are pairwise coprime, and none is a perfect power; so the exponents in the prime factorization of $b_j$ have greatest common divisor $1$ (the factorization is not computed). Put
\[
 D=\lcm(d_1,\dots,d_k),\qquad\beta_j=\sqrt[D]{b_j}>0,\qquad\text{so that}\quad\sqrt[d_i]{a_i}=\prod_j\beta_j^{\,h_je_{ij}D/d_i} .
\]
The exponents have polynomially many bits; with repeated squaring the given circuit becomes a circuit of polynomial size for a polynomial $g\in\Z[Y_1,\dots,Y_r]$ with $g(\beta_1,\dots,\beta_r)=f(\sqrt[d_1]{a_1},\dots)$. If $r=0$, we are testing an integer given by a circuit; this is covered by what follows.

\begin{lemma}\label{lem:order}
The field $K=\Q(\beta_1,\dots,\beta_r)$ has degree $D^r$, and $Y_j\mapsto\beta_j$ defines an injective homomorphism
\[
 \OO=\Z[Y_1,\dots,Y_r]/(Y_1^D-b_1,\dots,Y_r^D-b_r)\longrightarrow K .
\]
\end{lemma}
\begin{proof}
By Bl\"omer \cite[Lemma~4.6 in the ETH report, p.~9]{Bloemer}, the minimal polynomial of $\beta_j$ over $\Q(\beta_1,\dots,\beta_{j-1})$ is $X^{t_j}-c_j$, where $t_j$ is the least positive integer for which $c_j=\beta_j^{t_j}$ is an integer. Here $t_j=D$: if $\beta_j^t\in\Z$, taking prime valuations in $b_j^t=(\beta_j^t)^D$ gives $D\mid t\,v_\ell(b_j)$ for every prime $\ell\mid b_j$, and their greatest common divisor is $1$. Thus each successive field degree is $D$, and the monomials with exponents less than $D$ form a $\Q$-basis of $K$. Division by the monic binomials shows that the same monomials are a free $\Z$-basis of $\OO$. Their images are linearly independent, so the displayed homomorphism is injective. The case $r=0$ is immediate.
\end{proof}

\subsection*{Evaluation in a finite field}
Write $D=2^em$ with $m$ odd, put $J=\max(J_0,e+1)$, and let $p\in\PP(m,J,X)$ for some $X$, with $p\nmid\prod_jb_j$. Since $\gcd(m,p-1)=1$, $b_j$ has the unique $m$-th root $u_j=b_j^v$ in $\F_p$, $mv\equiv1$ modulo $p-1$. If $e=0$, put $\kappa=\F_p$ and $y_j=u_j$. If $e\ge1$, put $\kappa=\F_p[i]$, $i^2=-1$, which is a field with $p^2$ elements because $p\equiv3$ modulo $4$. The $2$-part of the order of the cyclic group $\kappa^\times$ is $2^a$ with
\[
 a=v_2(p-1)+v_2(p+1)\ge1+J\ge e+2 .
\]
An element of $\kappa^\times$ whose order has $2$-part at most $2^{a-1}$ is a square. The $2$-part of the order of $u_j\in\F_p^\times$ is at most $2$, and extracting a square root at most doubles the $2$-part of the order; so one can extract $e$ square roots in succession, with arbitrary choices of the signs, and obtains $y_j\in\kappa$ with $y_j^{2^e}=u_j$. Square roots in $\kappa$ are found by Las Vegas polynomial-time finite-field factorization \cite[Theorem~20.9, p.~537]{ShoupBook} and verified. In both cases $y_j^D=b_j$ in $\kappa$. Hence $Y_j\mapsto y_j$ defines a ring homomorphism
\[
 \phi\colon\OO\longrightarrow\kappa .
\]
By Lemma~\ref{lem:order} $g(Y)\in\OO$ is determined by the real number $\alpha=g(\beta_1,\dots,\beta_r)$. So if $\alpha=0$, then $g(y_1,\dots,y_r)=\phi(g(Y))=0$ in $\kappa$, \emph{for every such $p$ and every choice of the roots}.

Suppose $\alpha\neq0$ and let $N=|N_{K/\Q}(\alpha)|$, a positive integer. By the theorem of Cayley and Hamilton $\pm N=\alpha\alpha'$ with $\alpha'\in\Z[\alpha]\subset\OO$. So if $p\nmid N$, then $\phi(\alpha)\phi(\alpha')\neq0$ and $g(y_1,\dots,y_r)\ne0$, again for every choice of the roots. Let $s$ be the number of gates of the circuit for $g$ and $L\ge1$ an integer with $b_j\le2^L$ for all $j$ (the constants being at most $2^L$ as well). All conjugates of the $\beta_j$ have absolute value at most $2^L$, and a gate at most squares a bound that is at least $2$; so every conjugate of $\alpha$ has absolute value at most $2^{L2^s}$ and
\begin{equation}\label{eq:norm}
 \log_2N\le D^r\,L\,2^s .
\end{equation}
The number $B=D^rL2^s+rL+1$ has polynomially many bits, and $N\prod_jb_j$ has fewer than $B$ prime divisors.

\subsection*{The algorithm}
Compute the normalization, $D$, $m$, $e$, $J$ and $B$; draw a random $p\in\PP(m,J,X)$ as in Proposition~\ref{prop:primes} (with $w=0$); if $p$ divides $\prod b_j$, answer ``zero''; otherwise compute the $y_j$, evaluate the circuit for $g$ at $(y_1,\dots,y_r)$ in $\kappa$, and answer ``nonzero'' if the result is not $0$ and ``zero'' otherwise. If $\alpha=0$, the answer is ``zero''. If $\alpha\ne0$, the answer is wrong only if $p$ divides $N\prod b_j$, which has probability less than $B/|\PP|<\frac1{64}$. The expected running time is bounded by a polynomial $T$ in the input size; stopping after $64T$ steps, with the answer ``zero'', adds at most $\frac1{64}$ to the error probability. This proves Theorem~\ref{thm:flat}. \qed

\section{Proof of Theorem \ref{thm:nested}}

\begin{lemma}\label{lem:local}
Let $k\subset\R$ be a number field, $p$ a prime, and $k\to L$ an embedding into a finite extension $L$ of $\Q_p$ with residue field $\F_p$. Let $\alpha\in\R$ and $d\ge1$ with $\alpha^d\in k$ and $\gcd(d,p(p-1))=1$. Then there are a finite extension $L'$ of $L$ with residue field $\F_p$ and an embedding $k(\alpha)\to L'$ that extends $k\to L$.
\end{lemma}
\begin{proof}
We may assume $\alpha\ne0$. Let $s$ be minimal with $\gamma=\alpha^s\in k$; by Lemma~\ref{lem:real} $s\mid d$ and $k(\alpha)\cong k[X]/(X^s-\gamma)$. Let $\pi$ be a uniformizer of $L$ and $\gamma=\pi^vu$ with a unit $u$ of $L$. Since $s$ is prime to $p-1$ and to $p$, the $s$-th power map is bijective on $\F_p^\times$ and on the units congruent to $1$; so $u=w^s$ with a unit $w$. The extension $L'=L(\sqrt[s]\pi)$ is totally ramified, so its residue field is $\F_p$, and $X^s-\gamma$ has the root $(\sqrt[s]\pi)^vw$ in it.
\end{proof}

Let an odd-root circuit be given, let $m$ be the least common multiple of the degrees of its root gates, and $p$ a prime with $\gcd(m,p(p-1))=1$. Evaluate the circuit in $\F_p$ by using for a root gate of degree $d$ the bijection $x\mapsto x^{1/d}$ of $\F_p$, that is, $x\mapsto x^{d'}$ with $dd'\equiv1$ modulo $p-1$ (and $0\mapsto0$).

\begin{proposition}\label{prop:reduction}
Let $\alpha\in\R$ be the value of the circuit and $\bar\alpha\in\F_p$ the value of its evaluation in $\F_p$. If $\alpha=0$, then $\bar\alpha=0$. If $\alpha\neq0$ and $p$ does not divide $N_{\Q(\alpha)/\Q}(\alpha)$, then $\bar\alpha\ne0$. If $\alpha$ is an integer, then $\bar\alpha$ is its residue class modulo $p$.
\end{proposition}
\begin{proof}
The values of the gates are real algebraic integers. Adjoining the values of the root gates one after another to $\Q$ and applying Lemma~\ref{lem:local} each time, starting from $\Q\to\Q_p$, we obtain a number field $K\subset\R$ that contains the values of all gates, and an embedding of $K$ into a finite extension $L$ of $\Q_p$ with residue field $\F_p$. Let $\rho$ be the resulting homomorphism from the ring of integers of $K$ to $\F_p$. If $u$ is the value at the input of a root gate of degree $d$ and $v=\sqrt[d]u$, then $\rho(v)^d=\rho(u)$, so $\rho(v)$ is the unique $d$-th root of $\rho(u)$ in $\F_p$. By induction over the gates $\bar\alpha=\rho(\alpha)$. This gives the first and the third statement; and if $p$ does not divide the norm of $\alpha\ne0$, then $\alpha$ is a unit at all places above $p$, so $\rho(\alpha)\neq0$.
\end{proof}

Let $L\ge1$ be such that the inputs have absolute value at most $2^L$, let $s$ be the number of gates $+,\times$, and $\Delta$ the product of the degrees of the root gates. The conjugates of $\sqrt[d]u$ are $d$-th roots of conjugates of $u$; so root gates do not increase a bound that is at least $1$, and as before every conjugate of $\alpha$ has absolute value at most $2^{L2^s}$. The degree of $\alpha$ is at most $\Delta$. So the norm of $\alpha\neq0$ has fewer than $B=\Delta L2^s+1$ prime divisors, and $\log B$ is polynomial in the size of the circuit. Draw a random $p\in\PP(m,J_0,X)$ as in Proposition~\ref{prop:primes}, evaluate the circuit in $\F_p$, and answer accordingly; by Proposition~\ref{prop:reduction} and Proposition~\ref{prop:primes} this is a $\coRP$ algorithm, with the same treatment of the running time as before. \qed

\begin{proof}[Proof of Corollary \ref{cor:value}]
Draw $p$ as in the proofs, with the given $w$, so that $p>2^{w+1}$. For an odd-root circuit $\bar\alpha$ is the residue class of the value $\alpha\in\Z$ modulo $p$ by Proposition~\ref{prop:reduction}, for every such $p$; with $|\alpha|\le2^w$ this determines $\alpha$. For an instance of RIT repeat until $p\nmid\prod b_j$; then $\phi(g(Y))=\phi(\alpha)$ is the residue class of $\alpha$ in $\F_p\subset\kappa$.
\end{proof}

\begin{proposition}\label{prop:det}
There is a deterministic algorithm that, given an instance of RIT whose value is an integer of absolute value at most $2^w$, computes this integer in time polynomial in the size of the input, $w$ and the least common multiple $D$ of the degrees.
\end{proposition}
\begin{proof}
Use the notation of Section~3. If $D=1$, evaluate the integer circuit in $\Z/2^{w+2}\Z$ and recover its unique representative of absolute value at most $2^w$. Assume $D>1$. Let $p$ be the least prime that does not divide $D$; it is at most $D+1$. Let $f$ be the order of $p$ modulo $D(p-1)$, so that $f<Dp$, let $\kappa$ be the field with $p^f$ elements, $W$ the ring of integers of the unramified extension of $\Q_p$ with residue field $\kappa$, and $R=W[\pi]/(\pi^D-p)$, a free $\Z_p$-module of rank $fD$. Every $u\in\Z_p^\times$ has a $D$-th root in $W$: the order of its image in the cyclic group $\kappa^\times$ divides $p-1$, and $D(p-1)$ divides the order of this group, so the image is a $D$-th power; the root lifts by Hensel's lemma, since $p\nmid D$. Write $b_j=p^{v_j}u_j$ with $p\nmid u_j$, choose $w_j\in W$ with $w_j^D=u_j$, and put $y_j=\pi^{v_j}w_j$. Then $y_j^D=b_j$, and $Y_j\mapsto y_j$ defines a homomorphism $\OO\to R$. By Lemma~\ref{lem:order} the element $g(Y)$ of $\OO$ is the integer $\alpha=g(\beta_1,\dots,\beta_r)$. So the value of the circuit for $g$ at $(y_1,\dots,y_r)$ in the finite ring $R/p^{w+2}R$ is the class of $\alpha$, and $\alpha$ is determined by this class, because $|\alpha|\le2^w<\frac12p^{w+2}$. Since $p$ is small, an irreducible polynomial of degree $f$ over $\F_p$ \cite[Theorem~3.2, author pp.~3 and~8]{Shoup} and the roots of the $Y^D-u_j$ in $\kappa$ (by deterministic small-characteristic factorization \cite[Section~20.6, Exercises~20.14--20.17, pp.~544--545]{ShoupBook}) are found deterministically in time polynomial in $D$, and the elements of $R/p^{w+2}R$ have polynomial size.
\end{proof}
\noindent For square roots $p=3$, and $R=\Z_3[i][\sqrt3]$ has rank four: although the radicals may generate a field of degree $2^r$, the circuit is evaluated in a ring of rank four.

\begin{corollary}[Defined divisions and zero tests]\label{cor:divisions}
For either flat radical circuits as in Theorem~\ref{thm:flat}, or odd-root circuits as in Theorem~\ref{thm:nested}, allow rational constants and computed divisions, on the promise that every actual division is defined. Zero testing is in promise-$\coRP$, and promised integer values of absolute value at most $2^w$ can be computed without error in expected polynomial time. For register programs over either of these models, with fixed explicitly written root degrees, exact-zero tests, ordinary Boolean control and given polynomial bounds on the number of executed steps and the bit length of promised integer outputs, accepting bits and promised polynomial-bit integer outputs admit polynomial-time bounded-error simulation. The latter guarantee is $\mathsf{BPP}$ or $\mathsf{FBPP}$, not a Las Vegas guarantee. Proposition~\ref{prop:det} remains a statement about division-free RIT.
\end{corollary}
\begin{proof}
Maintain a pair $(A,B)$ of division-free circuit values representing $A/B$, with $A,B$ algebraic integers and $B\ne0$ on the promised input. Rational constants start with their integer numerator and nonzero denominator. Addition, multiplication and division use
\[
 (A_1B_2+A_2B_1,B_1B_2),\quad
 (A_1A_2,B_1B_2),\quad
 (A_1B_2,B_1A_2),
\]
respectively. For an odd root of degree $d$, use
\[
 \left(\sqrt[d]{AB^{d-1}},B\right).
\]
The quotient of this pair is the unique real $d$-th root of $A/B$, including when $B<0$. Repeated squaring and sharing of prior gates keep the circuit size polynomial in the binary description. In the flat case no new root operation is needed.

Zero testing reduces to the integral numerator. For bounded integer output $z=A/B$, evaluate both components and reject a trial if the reduced denominator is zero. Every completed trial gives $\bar A/\bar B=z\bmod p$, since the exact relation $A-zB=0$ is preserved by the same ring homomorphism. The norm bound for the nonzero denominator, together with the existing radicand exclusions in the flat case, supplies a polynomial-bit bad-prime budget; sample with this enlarged budget and $p>2^{w+1}$. Trials succeed with probability bounded below and every completed trial gives the correct integer.

For a register program, fix its actual characteristic-zero execution path. At each zero test include the norm of its nonzero numerator, and include the norms of the nonzero denominators encountered on this path. The number of factors and polynomial-bit upper bounds for their logarithms follow from the step bound and the circuit estimates above; one can choose a uniform budget from the program description and step bound without knowing the path. Outside this finite set of bad primes, induction on the first possible divergent branch proves that all tests and divisions agree with the actual path. The output is therefore correct. A modular zero denominator causes the simulation to abort with a fixed default output. Sample using the enlarged budget, and truncate sampling and execution at the given polynomial bounds as above. The union bound gives bounded error. At bad primes a false zero may change the path, which is why this argument gives no Las Vegas assertion for branching programs.
\end{proof}

\begin{remark}\label{rem:mixed}
The field used in Theorem~\ref{thm:nested} is $\F_p$; its local extension is a proof device and is not constructed. If flat radicals of even degree occur at the inputs and computed odd roots have degrees prime to $3$, a similar algorithm works in $\F_{p^2}$. Let $D$ be the least common multiple of the flat degrees, take $J\ge\max(J_0,v_2(D)+1)$, and let $M$ be the least common multiple of the odd parts of the flat degrees and the computed odd degrees. Use the single class $p\equiv-1\pmod{2^J}$, $p\equiv2\pmod M$, and exclude primes dividing the normalized radicands. For every computed odd degree $d$, one then has $\gcd(d,p(p^2-1))=1$. The last assertion of Proposition~\ref{prop:primes} supplies these primes with the required density.

For soundness, the chosen finite-field roots of the flat binomials lift by Hensel's lemma to the ring of integers of the unramified quadratic extension of $\Q_p$, because $p\nmid D\prod b_j$. The resulting homomorphism from $\OO$ extends to an embedding of $K=\OO\otimes\Q$. Lemma~\ref{lem:local} applies with residue field $\F_{p^2}$ after replacing $p-1$ by $p^2-1$, and handles the computed odd roots. The same norm bounds and bad-prime argument give a one-sided zero test. Every prime $p>3$ has $3\mid p^2-1$, so this particular method does not handle computed cube roots over $\F_{p^2}$.
\end{remark}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, and Claude Opus~5.5 (Anthropic) at effort max wrote the mathematics and the text. Gemini~4 Neon (Google) at extra high effort proofread the whole paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

\begingroup\raggedright\endgroup
\end{document}